\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,microtype,needspace}
\usepackage{xcolor}
\definecolor{ink}{HTML}{173F59}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={Consistent recovery of a normalized information cost from growing choice designs},pdfauthor={Etsuo Kato}}
\newcounter{result}
\newcommand{\resultheading}[2]{%
  \par\medskip\Needspace{5\baselineskip}%
  \refstepcounter{result}\label{#2}\noindent\textbf{#1~\theresult}%
}
\begin{document}
\begin{center}
{\LARGE\bfseries Consistent recovery of a normalized information cost from growing choice designs\par}
\medskip
{\large Etsuo Kato\par}
3 January 2027
\end{center}
\begin{abstract}
We recover an unknown convex information cost and a reward contrast from choices on a fixed three-action mean constraint. If the normalized derivative $h_0(x)=f'(e^x)$ of the true generator $f$ is strictly increasing, Lipschitz and onto $\mathbb R$, the full choice map identifies it among normalized nondecreasing Lipschitz candidates, even when competitors allow ties. Without surjectivity, recovery can still hold on a bounded interval, but distinct derivatives can also generate identical choices at every reference. On a growing dense design, approximate score minimizers converge locally uniformly when the maximum log-odds error vanishes. A second linear program uses binomial confidence intervals for each choice. It gives simultaneous confidence bands without a known distance from the endpoints. With stage error levels $\alpha_n=\alpha/[n(n+1)]$, the bands shrink almost surely on compact intervals if the number $N_n$ of independent draws per reference satisfies $N_n/\log(n+1)\to\infty$. A finite-design lower bound quantifies the effect of gaps in the observed log ratios.
\end{abstract}

\section{The inverse problem}

We observe the distribution of choices as a known reference law varies. The feasible distributions lie on a fixed line segment. Each interior choice yields one equation coupling three values of the unknown derivative. The central question is whether these equations determine the derivative even when competing objectives allow ties.

Kato~\cite{I1} classifies convex costs rationalizing KL choices, including a possible nonsmooth ambiguity at zero contrast. Kato~\cite{I2} studies stability from uniform choice discrepancies and finite-design estimation with a spline conditioning assumption. We address the question of consistency for growing designs raised there. Our proof uses compactness and exact identification, requiring no uniform lower bound on spline singular values. It supplies no rate for the inverse problem. We prove the identification step here for every strictly increasing derivative in the normalized Lipschitz class that maps onto $\mathbb R$. If KL were imposed on the estimator, one exact choice would already determine the contrast.

This problem belongs to inverse optimization. Bertsimas, Gupta and Paschalidis~\cite{BGP} estimate equilibrium models using variational inequalities, including nonparametric specifications. Aswani, Shen and Siddiq~\cite{ASS} study consistency with noisy optimal decisions. Lin, Yin and Liu~\cite{LYL} study perturbed utility models, including estimation with a fixed finite dictionary of perturbations. Our procedure allows all functions satisfying the stated shape and normalization constraints. Here the unknown function enters three terms of one scalar optimality condition, and repeated sampling yields intervals for the locations where that condition holds. In the information acquisition literature, Denti~\cite{D} studies nonparametric identification of posterior-separable costs, and Bloedel, Denti and Pomatto~\cite{BDP} develop divergence-based costs over experiments. Our observations concern a single distribution relative to a known reference under a fixed mean constraint.

\subsection{Choices and scores}

Let $\Delta^\circ=\{p\in(0,1)^3:\sum_i p_i=1\}$. Fix action values $s=(-a,0,b)$ with $a,b>0$ and target mean $0\le m<b$. Set
\[
r=m/b,\quad d=1-r,\quad \lambda=b/(a+b),\quad \rho=1-\lambda.
\]
The points of $\Delta^\circ$ satisfying $s\cdot q=m$ are exactly
\[
q(t)=(\lambda t,d-t,r+\rho t),\qquad 0<t<d.
\]
Write $v=q'(t)=(\lambda,-1,\rho)$ and $L(t)=\log(t/(d-t))$. For a convex generator $f$ with $f(1)=0$, write $D_f(q\Vert p)=\sum_i p_i f(q_i/p_i)$. The decision maker minimizes $D_f(q\Vert p)-R\cdot q$ over these feasible distributions. The reward $R\cdot q(t)$ equals a constant plus $Kt$ along this line, with $K=v\cdot R$.

For fixed finite $H\ge1$, let $\mathcal H_H$ consist of functions on $\mathbb R$ satisfying
\[
h(0)=0,\qquad h(1)=1,\qquad
0\le h(y)-h(x)\le H(y-x)\quad(x<y).
\]
Define
\[
f_h(u)=\int_1^u h(\log z)\,dz,\qquad u>0.
\]
We fix $H$ before sampling. If it excludes the true derivative, the consistency and coverage guarantees below need not hold. The function $f_h$ is convex, $f_h'(1)=0$ and $f_h'(e)=1$. These normalizations remove an affine ambiguity and fix scale. The identity $h(x)=x$ gives $f_h(u)=u\log u-u+1$ and $D_{\mathrm{KL}}(q\Vert p)=\sum_i q_i\log(q_i/p_i)$. The derivative of $D_{f_h}(q(t)\Vert p)-Kt$ is
\[
S_p(h,K,t)=\sum_i v_i h(\log(q_i(t)/p_i))-K.
\]
Assume the generating pair is $(h_0,\kappa)\in\mathcal H_H\times\mathbb R$, with $h_0$ strictly increasing and $h_0(-\infty)=-\infty$. Its score increases strictly from $-\infty$ to $+\infty$ because the first mass vanishes at the left endpoint and the second at the right. The third mass also vanishes on the left if $r=0$. Hence the unique minimizer $t^*(p)$ is interior and continuous in $p$ (bracket its zero by two strict signs). For a candidate $g\in\mathcal H_H$, a zero score suffices for minimization by convexity. We allow other minimizers.

\subsection{The estimator}\label{sec:estimate}

Let $(p_j)_{j\ge1}$ be dense in $\Delta^\circ$, with coordinates $p_{ji}$, and write $t_j=t^*(p_j)$. At stage $n$ observe $\tilde t_{nj}\in(0,d)$ for $j\le n$. Put
\[
M_n(h,K)=\max_{j\le n}|S_{p_j}(h,K,\tilde t_{nj})|,\qquad
\epsilon_n=\max_{j\le n}|L(\tilde t_{nj})-L(t_j)|.
\]
Choose any feasible pair satisfying
\[
M_n(\hat h_n,\hat K_n)\le
\inf_{(h,K)\in\mathcal H_H\times\mathbb R} M_n(h,K)+\tau_n,
\qquad \tau_n\ge0,\quad \tau_n\to0.
\]
Sort the distinct knots $\log(q_i(\tilde t_{nj})/p_{ji})$ together with $0,1$. Use one variable per knot, impose the two normalizations and adjacent slope bounds, and bound both signs of each score by a common variable to be minimized. Linear interpolation and constant extension give a feasible function for every feasible knot vector. Conversely, restriction preserves every score. The knot values are bounded by $H|x|$ at knot $x$, and one score bounds $K$ on any bounded residual sublevel. Thus the linear program attains its minimum.

\section{Identification from exact choices}

Write $x_i(p)=\log(q_i(t^*(p))/p_i)$ and
\[
C(p)=\lambda e^{-x_1(p)}-e^{-x_2(p)}+\rho e^{-x_3(p)}.
\]
For a candidate $(g,K)\in\mathcal H_H\times\mathbb R$, define $\phi=g\circ h_0^{-1}$ on the open interval $J=h_0(\mathbb R)$.

\resultheading{Lemma}{res:local}\textbf{ (local identification).} Suppose $S_p(g,K,t^*(p))=0$ for every $p\in\Delta^\circ$. At every reference with $C\ne0$, $\phi$ is affine near each of the three values $y_i=h_0(x_i)$, with the same slope at all three. If $G$ is a nonempty connected open subset of $\{C\ne0\}$ and $I=\bigcup_i\overline{x_i(G)}$ is an interval containing $0,1$, then $g=h_0$ on $I$ and $K=\kappa$.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} Vary $y_1,y_3$ independently near their given values. Set $y_2=\lambda y_1+\rho y_3-\kappa$, $x_i=h_0^{-1}(y_i)$ and $u_i=e^{-x_i}$. The normalization $\sum_i q_i(t)u_i=1$ gives
\[
t=\frac{1-du_2-ru_3}{\lambda u_1-u_2+\rho u_3}.
\]
By continuity this stays in $(0,d)$ on a small open rectangle. Then $p_i=q_i(t)u_i$ defines a reference with this optimum by the true score equation. Consequently
\[
\phi(\lambda y_1+\rho y_3-\kappa)
=\lambda\phi(y_1)+\rho\phi(y_3)-K.
\]
Compare the equation at $(y_1+\xi/\lambda,y_3)$ and $(y_1,y_3+\xi/\rho)$ for small $\xi$. On a smaller rectangle the left sides agree, so
\[
\lambda[\phi(y_1+\xi/\lambda)-\phi(y_1)]
=\rho[\phi(y_3+\xi/\rho)-\phi(y_3)]=B_0(\xi).
\]
Independence of the base points makes the common value a function of $\xi$ alone. Telescoping on a still smaller rectangle gives $B_0(\xi+\xi')=B_0(\xi)+B_0(\xi')$ for small arguments. Continuity and rational subdivision give $B_0(\xi)=c\xi$. This proves affinity with slope $c$ near $y_1,y_3$, and the equation gives the same slope near $y_2$.

The slope is locally constant in $p$ and hence constant on $G$. On each interval $x_i(G)$ the function $g-c h_0$ is locally constant and thus constant, including on its closure by continuity. The three closed intervals have connected union, so their constants agree. The values at $0,1$ give $g=h_0$ on $I$, and substitution gives $K=\kappa$.~$\square$

\subsection{Global recovery by varying the reference}

\resultheading{Theorem}{res:global}\textbf{ (global identification).} Let $h_0\in\mathcal H_H$ be strictly increasing and onto $\mathbb R$. For every allowed mean and every $\kappa\in\mathbb R$, if $(g,K)\in\mathcal H_H\times\mathbb R$ satisfies the candidate score equation at all the true choices, then $g=h_0$ everywhere and $K=\kappa$.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} We first use the second coordinate to determine $\phi$ on a half-line containing the normalization points. We then recover the remaining values using the first coordinate and choices near the left endpoint.

Write $U(y)=\exp(-h_0^{-1}(y))$. This is a continuous decreasing bijection from $\mathbb R$ to $(0,\infty)$. Put $a_*=h_0(\log d)\le0$, so $U(a_*)=1/d$. For any triple satisfying $y_2=\lambda y_1+\rho y_3-\kappa$, put $u_i=U(y_i)$. The affine function $\sum_i q_i(t)u_i$ has endpoint values
\[
N_0=du_2+ru_3,\qquad N_d=d\lambda u_1+(d\rho+r)u_3.
\]
Whenever $N_0<1<N_d$, there is an interior $t$ where this function equals one. Then $p_i=q_i(t)u_i$ realizes the triple at the true optimum, $C(p)=(N_d-N_0)/d>0$, and
\[
\lambda\phi(y_1)+\rho\phi(y_3)-K=\phi(y_2). \tag{1}\label{eq:score}
\]
\Needspace{4\baselineskip}\noindent \textbf{The upper interval.} Fix any $y_2>a_*$. As $y_1\to-\infty$ with $y_3=(y_2+\kappa-\lambda y_1)/\rho$, we have $N_0\to dU(y_2)<1$ and $N_d\to\infty$. Lemma~\ref{res:local} therefore makes $\phi$ locally affine at every such $y_2$. The local affine functions agree on overlaps, so connectedness gives one affine function on $(a_*,\infty)$. Continuity extends it to $a_*$. Since $\phi(0)=0$ and $\phi(1)=1$, it is the identity on $[a_*,\infty)$.

\Needspace{4\baselineskip}\noindent \textbf{The lower interval.} Fix $y_1<a_*$. Regard $y_3$ as free and let $y_2=\lambda y_1+\rho y_3-\kappa$. As $y_3$ runs from $-\infty$ to $+\infty$, $N_0$ decreases continuously from infinity to zero. Denote by $e(y_1)$ its unique level-one point. At that point $dU(y_2)\le1$, so $y_2\ge a_*$. The map $e$ is continuous by bracketing. Increasing $y_1$ at fixed $y_3$ strictly lowers $N_0$, so restoring level one requires a strictly smaller $y_3$.

If $e(y_1)\le a_*$, then at $y_3=e(y_1)$ we have $u_1>1/d$ and $u_3\ge1/d$. The coefficients in $N_d$ are positive and sum to one, hence $N_d>1/d\ge1$. Increasing $y_3$ slightly gives $N_0<1<N_d$ and $y_2>a_*$. Lemma~\ref{res:local} transfers the unit slope at $y_2$ to a neighborhood of $y_1$.

If $e(y_1)>a_*$, we need a limiting score identity even when $N_d$ is below one at $e(y_1)$. For sufficiently small $t>0$ solve
\[
(d-t)U(\lambda y_1+\rho y_3-\kappa)+(r+\rho t)U(y_3)
=1-\lambda tU(y_1).
\]
The right side is positive and the left side decreases continuously from infinity to zero. The unique solution tends to $e(y_1)$ as $t\downarrow0$, by bracketing the limiting root. Each solution gives a positive reference by normalization, so~\eqref{eq:score} holds regardless of the sign of $C$. In the limit $y_3>a_*$ and $y_2\ge a_*$. Subtracting the true score identity gives $\phi(y_1)-y_1=(K-\kappa)/\lambda$.

Consequently $\phi(y)-y$ is locally constant throughout $(-\infty,a_*)$. The strict case $e(y)>a_*$ is open, and the unit-slope argument includes equality. Connectedness and continuity at $a_*$ make the constant zero. Equation~\eqref{eq:score} now yields $K=\kappa$. The proof also covers $r=0$, when $a_*=0$ and the limiting second coordinate is zero.~$\square$

\resultheading{Corollary}{res:examples}\textbf{ (examples).} Theorem~\ref{res:global} applies to KL, to $h_0(x)=x$ for $x\ge0$ and $h_0(x)=c_-x$ for $x<0$ with $0<c_-\le H$, and to
\[
h_0(x)=\frac{x+\eta\sin x}{1+\eta\sin 1},
\qquad 0<|\eta|<1,\quad H\ge\frac{1+|\eta|}{1+\eta\sin 1}.
\]
\Needspace{4\baselineskip}\noindent \textbf{Proof.} Each function is normalized, strictly increasing and onto. The piecewise linear slopes are $1,c_-$, while the last derivative is $(1+\eta\cos x)/(1+\eta\sin 1)$. These give the required bounds.~$\square$

The piecewise linear example with $c_-\ne1$ shows explicitly that analyticity is unnecessary. For KL we recover the continuous normalized case of~\cite{I1} while allowing ties for competitors.

\subsection{What can happen without surjectivity}\label{sec:bounded}

\Needspace{4\baselineskip}\noindent \textbf{Recovery on a bounded interval.} Let $a=b$, $m=\kappa=0$ and $M\ge1$. Set
\[
h_0(x)=
\begin{cases}
x,&x\le M,\\
M+1-e^{-(x-M)},&x>M.
\end{cases}
\]
This normalized derivative is strictly increasing and $1$-Lipschitz, with upper limit $M+1$. For $0<t<1$ and $\theta>0$ put
\[
z=\log(1-t+t\cosh\theta),\qquad
(x_1,x_2,x_3)=(z-\theta,z,z+\theta).
\]
Restrict the parameters to $z+\theta<M$. Then the masses $p_i=q_i(t)e^{-x_i}$ sum to one. Since all three arguments lie below $M$, the identity \mbox{$(x_1+x_3)/2=x_2$} gives the true score equation. We also have \mbox{$C=e^{-z}(\cosh\theta-1)>0$}.

The parameter domain is connected. Decreasing either parameter preserves the strict inequality, so any two points can be joined through their coordinatewise minimum. Its image $G$ is open in the simplex since the unrestricted map has continuous inverse
\[
\theta=\tfrac12\log(p_1/p_3),\qquad
t=\frac{2\sqrt{p_1p_3}}{p_2+2\sqrt{p_1p_3}}
\]
on $p_1>p_3$. Since $0<z<\theta$, we have $-M<x_1<0<x_2<x_3<M$. As $\theta\downarrow0$ both outer coordinates approach zero. Taking $\theta\uparrow M$ and $t$ sufficiently small that $z<M-\theta$ makes them approach $-M$ and $M$, respectively. Connectedness thus gives $I=[-M,M]$ in Lemma~\ref{res:local}. The choices determine $K=\kappa$ and $g=h_0$ on this interval. Example~\ref{res:failure} shows that even agreement on observed arguments can fail for other bounded-above derivatives.

\resultheading{Example}{res:failure}\textbf{.} Take $m=\kappa=0$, $a=b$ and $H=4$. Define
\[
Y(x)=
\begin{cases}
1-e^{-x},&x\ge-\log 2,\\
-1+2(x+\log 2),&x<-\log 2,
\end{cases}
\quad
\psi(y)=
\begin{cases}
y+\tfrac{3}{10}y(1-y^2),&|y|\le1,\\
y,&|y|>1.
\end{cases}
\]
Let $c_Y=Y(1)$ and take $h_A=Y/c_Y$, $h_B=\psi(Y)/\psi(c_Y)$. Both are strictly increasing and normalized. Indeed $Y$ has slopes in $(0,2]$, and $\psi$ has slopes between $0.4$ and $1.3$ wherever differentiable. Since $c_Y>0.63$ and $\psi(c_Y)>0.7$, both Lipschitz constants are below four. The functions differ even on the observed range since $\psi(y)/y$ varies on $(0,1)$.

For any positive reference take $t=1-p_2$. Then $x_2=0$ and $e^{-x_1}+e^{-x_3}=2$, with both summands in $(0,2)$. Thus $Y(x_1)=-Y(x_3)$, and oddness of $\psi$ gives both score equations. Strict increase ensures uniqueness. Taking $h_0=h_A$, $g=h_B$ and $K=0$ gives $C=0$ everywhere. Both derivatives are bounded above. Even the entire choice map cannot distinguish the two derivatives. Thus Theorem~\ref{res:global} can fail if surjectivity is dropped.

\section{From identification to consistency}

\resultheading{Theorem}{res:consistency}\textbf{.} Assume $\epsilon_n\to0$ and one of the following conditions.

\begin{enumerate}
\item The generating derivative is onto $\mathbb R$. Set $I=\mathbb R$.
\item There is a set $G$ satisfying the interval and normalization conditions of Lemma~\ref{res:local}. Use its interval $I$. Section~\ref{sec:bounded} gives an example with $I=[-M,M]$ for a bounded-above derivative.
\end{enumerate}

Then every sequence of approximate solutions from Section~\ref{sec:estimate} satisfies
\[
\hat K_n\to\kappa,\qquad
\sup_{x\in W}|\hat h_n(x)-h_0(x)|\to0
\]
for every compact $W\subset I$. In particular the conclusion holds on every bounded closed interval for the generating derivatives in Corollary~\ref{res:examples}.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} Since $dt/dL=t(d-t)/d$, the derivatives of the three log masses in $L$ are
\[
\frac{d-t}{d},\qquad -\frac{t}{d},\qquad
\frac{\rho t}{r+\rho t}\frac{d-t}{d}.
\]
Their absolute values are at most one. Since $\sum_i|v_i|=2$, moving the evaluation points changes any score by at most $2H\epsilon_n$. The true pair therefore has $M_n\le2H\epsilon_n$. Moving back after minimization gives
\[
\max_{j\le n}|S_{p_j}(\hat h_n,\hat K_n,t_j)|
\le4H\epsilon_n+\tau_n.
\]
The score at the first reference bounds $|\hat K_n|$ by $2H\max_i|x_i(p_1)|+4H\epsilon_n+\tau_n$. No prior bound on the contrast is needed. The inequalities $|\hat h_n(x)|\le H|x|$ and equicontinuity give, by Arzel\`a--Ascoli and diagonal extraction on $[-k,k]$, a locally uniformly convergent subsequence of any subsequence. Extract the contrasts simultaneously. The limit $(g,K)$ is feasible. Each fixed design equation passes to the limit and continuity of $t^*$ extends it by density to every positive reference. Theorem~\ref{res:global} or Lemma~\ref{res:local} identifies the limit on $I$ and fixes the contrast. A subsequence violating either conclusion would admit a further subsequence with that very conclusion, a contradiction.~$\square$

For $u>0$ with the segment between $0$ and $\log u$ contained in $W$, integration bounds the generator error by $|u-1|\sup_W|\hat h_n-h_0|$.

\section{Sampling and simultaneous confidence bands}

At stage $n$ take $N_n$ independent draws from each $q(t_j)$, $j\le n$. Let $\hat q_{nj,i}$ be their empirical frequencies. Estimate the log odds directly by
\[
\tilde L_{nj}=\log\frac{\hat q_{nj,1}}{\lambda\hat q_{nj,2}},
\qquad \tilde t_{nj}=L^{-1}(\tilde L_{nj}).
\]
Set $\tilde L_{nj}=0$ if either frequency vanishes. This rule uses no endpoint bound. Let $0<\beta_n\le\min_{j\le n}\min(t_j,d-t_j)$, so $\beta_n\le d/2$.

\resultheading{Proposition}{res:sampling}\textbf{.} For $0<\delta<1$, write $\Lambda(\delta)=\log((1+\delta)/(1-\delta))$. Then
\[
\Pr\{\epsilon_n>\Lambda(\delta)\}
\le4n\exp(-N_n\lambda\beta_n\delta^2/3).
\]
In particular, under either identification condition of Theorem~\ref{res:consistency}, its conclusion holds almost surely if $N_n\beta_n/\log(n+1)\to\infty$.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} For a Bernoulli frequency of mean $p$, the probability of relative error exceeding $\delta$ is at most $2\exp(-N_np\delta^2/3)$. Indeed the moment generating function of the count is bounded by $\exp(N_np(e^\theta-1))$. Exponential Markov bounds with $\theta=\log(1\pm\delta)$ give the two exponents
\[
-N_np\bigl[(1\pm\delta)\log(1\pm\delta)\mp\delta\bigr].
\]
Both brackets are at least $\delta^2/3$, by integration of $\log(1+x)\ge x-x^2/2$ and $-\log(1-x)\ge x$ on $[0,\delta]$.

Both relevant probabilities are at least $\lambda\beta_n$. Outside the union of the $2n$ failure events both frequencies are positive and the estimated odds divided by the true odds lie between $(1-\delta)/(1+\delta)$ and its reciprocal. This proves the bound. Take $\delta_n^2=12\log(n+1)/(N_n\lambda\beta_n)$. Eventually $\delta_n<1$, and the failure probabilities are bounded by $4n/(n+1)^4$. Borel--Cantelli gives $\epsilon_n\to0$ almost surely. No independence between stages is required.~$\square$

For KL and known $|\kappa|\le B$, solve the KL score at $-B$ and $B$ to obtain $t_j^-$ and $t_j^+$. Monotonicity in the contrast makes $\min_{j\le n}\min(t_j^-,d-t_j^+)$ a valid advance bound. It need not apply to an unknown non-KL cost. For example, when $m=0$ the KL odds equal $e^\kappa(p_1/\lambda)^\lambda(p_3/\rho)^\rho/p_2$. If all coordinates through stage $n$ are at least $\gamma_n$, these odds lie between $c_1\gamma_n$ and $c_2/\gamma_n$ for positive constants depending only on $\lambda,B$. Thus one can take $\beta_n$ proportional to $\gamma_n$.

\subsection{Confidence bands without an endpoint bound}

Kuusela and Stark~\cite{KS} obtain simultaneous intervals by projecting a shape-constrained confidence set in a statistical inverse problem. We use this principle for the cost derivative. Score monotonicity converts uncertainty about the location of a choice into linear inequalities, and identification then yields contraction of the set.

A known $\beta_n$ would allow one common score tolerance via Proposition~\ref{res:sampling}. For unknown costs we can instead keep each observation as an interval and use monotonicity of the score. This gives a different linear program from Section~\ref{sec:estimate}.

At a fixed stage choose $0<\alpha_n<1$ and put $\omega_n=\alpha_n/(4n)$. For $i=1,2$ and $j\le n$, let $k_{ij}=N_n\hat q_{nj,i}$. Use the closed Clopper--Pearson interval~\cite{CP} of probabilities $z\in[0,1]$ satisfying both
\[
\mathbb P_z(X\le k_{ij})\ge\omega_n,\qquad
\mathbb P_z(X\ge k_{ij})\ge\omega_n,\qquad X\sim\mathrm{Binomial}(N_n,z).
\]
Denote this interval by $\mathcal B_{ij}$. Intersect the two restrictions on each choice to obtain
\[
T_{nj}=\{t\in[0,d]:\lambda t\in \mathcal B_{1j},\ d-t\in \mathcal B_{2j}\}.
\]
Write a nonempty $T_{nj}$ as $[\underline t_{nj},\overline t_{nj}]$. If any interval misses $(0,d)$, declare the feasible set empty. Otherwise define $\mathcal R_n$ to be all pairs in $\mathcal H_H\times\mathbb R$ satisfying, for every $j\le n$,
\[
S_{p_j}(h,K,\underline t_{nj})\le0\quad\text{if } \underline t_{nj}>0,\qquad
S_{p_j}(h,K,\overline t_{nj})\ge0\quad\text{if } \overline t_{nj}<d.
\]
When both endpoints are interior, continuity and monotonicity make the two inequalities equivalent to the existence of a zero of the candidate score somewhere in $T_{nj}$. Each retained score uses positive masses. A zero count can leave a one-sided constraint. No logarithm of zero is needed. Use the log ratios at all retained endpoints as knots together with $0,1$ and any query point $x$. Section~\ref{sec:estimate} then gives an exact linear program for minimizing or maximizing $h(x)$. If $\mathcal R_n$ is empty, report that fact and use $\mathcal H_H\times\mathbb R$ as a fallback. Write $\mathcal F_n$ for the resulting set and $\underline h_n,\overline h_n$ for its lower and upper function envelopes.

\resultheading{Proposition}{res:bands}\textbf{ (simultaneous coverage and consistency).} At each stage,
\[
\Pr\{(h_0,\kappa)\in\mathcal R_n\}\ge1-\alpha_n.
\]
In particular the band $[\underline h_n(x),\overline h_n(x)]$ covers $h_0(x)$ simultaneously for all $x$ with at least this probability. For $0<\alpha<1$, choose $\alpha_n=\alpha/[n(n+1)]$ to obtain coverage across all stages with probability at least $1-\alpha$.

Under either identification condition of Theorem~\ref{res:consistency}, if $\sum_n\alpha_n<\infty$ and $\log(4n/\alpha_n)/N_n\to0$, then almost surely for every compact $W\subset I$,
\[
\sup_{(h,K)\in\mathcal F_n}
\left(|K-\kappa|+\sup_{x\in W}|h(x)-h_0(x)|\right)\longrightarrow0.
\]
In particular the displayed polynomial allocation requires only $N_n/\log(n+1)\to\infty$. Consequently any measurable choice of a pair from $\mathcal F_n$ is a strongly consistent estimator on the identified domain. For example, choose one feasible knot vector and contrast deterministically for each count array, interpolate as in Section~\ref{sec:estimate}, and use the identity and zero contrast on fallback. There are only finitely many count arrays at each stage, so this selection is measurable. Unlike the sufficient condition for the frequency-ratio estimator in Proposition~\ref{res:sampling}, this sample size condition involves no $\beta_n$.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} At the true probability, each binomial tail evaluated at the observed count falls below $\omega_n$ with probability at most $\omega_n$. For the lower tail, the offending counts form an initial segment of total probability below $\omega_n$, and the upper tail follows by reversal. The union bound over $4n$ tails yields simultaneous inclusion of all $t_j$ in their intervals. The score is nondecreasing in $t$ because each positive-weight log ratio increases and the negative-weight one decreases. Thus the true pair satisfies every retained inequality. This proves coverage, including the assertion across stages by another union bound.

By Borel--Cantelli, almost surely all intervals contain their true choices at every sufficiently large stage. For any $z\in \mathcal B_{ij}$, Hoeffding's inequality~\cite{Hoe} applied to the tail on the side of the observed count gives
\[
|z-k_{ij}/N_n|\le b_n^*:=\sqrt{\log(1/\omega_n)/(2N_n)}.
\]
Indeed that tail is at least $\omega_n$ by construction and at most $\exp(-2N_n|z-k_{ij}/N_n|^2)$. The second count alone gives $\operatorname{diam}(T_{nj})\le2b_n^*\to0$. For each fixed $j$ both endpoints therefore tend to $t_j\in(0,d)$, so eventually both inequalities are present. This argument needs no uniform distance from the boundary.

For any sequence of feasible pairs, the two inequalities at the first reference eventually bound $K$ on both sides since $|h(x)|\le H|x|$ and the endpoint log ratios converge. Extract a subsequence as in Theorem~\ref{res:consistency}. For each fixed $j$ local uniform convergence and convergence of the two endpoints force the limiting score to be both nonpositive and nonnegative at $t_j$. Density and identification finish the argument. If the supremum failed to converge to zero, selecting violating pairs along a subsequence would give the same contradiction. The fallback is eventually unused. The same probability-one event of eventual inclusion works for every compact $W\subset I$, since the argument after inclusion is deterministic.~$\square$

Proposition~\ref{res:bands} gives no rate of contraction. Even with many draws per reference, a finite design can leave a wide band. A large width at a particular argument does not by itself tell us which additional reference, if any, will narrow the band there.

\section{A finite-design lower bound}

\resultheading{Proposition}{res:gap}\textbf{.} Fix a finite design, a contrast $\kappa$ and its KL choices $t_j$. Let $W$ be a compact interval containing $[A,A+\ell]$, $\ell>0$, where the open interval $(A,A+\ell)$ avoids $0,1$ and every $\log(q_i(t_j)/p_{ji})$. For $H>1$, every estimator based on exact choices or independent samples from them satisfies
\[
\sup_h \mathbb E_{h,\kappa}\|\hat h-h\|_{\infty,W}
\ge \frac{\ell}{2}\min(1,H-1),
\]
where the supremum runs over all strictly increasing onto members of $\mathcal H_H$ at the fixed contrast. This is the same generating class as in the global case of Theorem~\ref{res:consistency}. The alternatives may depend on the finite design.

\Needspace{4\baselineskip}\noindent \textbf{Proof.} For $0<\sigma<\min(1,H-1)$ define the tent function
\[
\Theta(x)=
\begin{cases}
\sigma\min(x-A,A+\ell-x), & A\le x\le A+\ell,\\
0, & \text{otherwise}.
\end{cases}
\]
The functions $h_\pm(x)=x\pm\Theta(x)$ have slopes between $1-\sigma$ and $1+\sigma$ and preserve both normalizations. Their scores vanish at every specified choice, which remains unique. Under the common data law the two expected losses sum to at least $\|h_+-h_-\|_{\infty,W}=\sigma\ell$. Let $\sigma$ increase to $\min(1,H-1)$.~$\square$

\par\medskip\Needspace{4\baselineskip}\noindent \textbf{Exact LP example.} Let $H=2$, $a=b$, $m=\kappa=0$ and $p=(1/4,1/2,1/4)$. The exact choice is $t=1/2$, so all three log ratios vanish and the score fixes $K=0$. Inserting $1/2$ between the normalization knots gives $0\le h(1/2)\le1$, with both endpoints feasible. The resulting width is one. Strictly increasing competitors approach both endpoints, giving worst-case error at least $1/2$ on $[0,1]$. The identity attains that bound there by the slope constraints alone.

The same example illustrates why the confidence band can remain wide. Whenever the choice interval contains $1/2$, every normalized candidate with $K=0$ satisfies the retained endpoint inequalities, since its score vanishes at $1/2$. The band at $x=1/2$ is then exactly $[0,1]$, regardless of the number of draws at this single reference.

Theorem~\ref{res:consistency} gives qualitative convergence at identified truths. A quantitative rate would require control of how finite reference sets constrain the derivative between observations. In particular, along designs with gaps of lengths $\ell_n>0$ as in Proposition~\ref{res:gap}, a uniform expected error of order $o(\ell_n)$ is impossible for fixed $H>1$. Density alone specifies no rate of gap closure.

\Needspace{13\baselineskip}
\section*{AI assistance}
\small
ChatGPT (GPT-6.3 Astra) was used throughout the research, drafting and revision process. Work with Codex included checking proofs, investigating prior work, revising the manuscript, and preparing and checking the LaTeX source and PDF. The mathematical contributions of ChatGPT include the frequency-ratio estimator, the endpoint score inequalities and the proof of almost sure contraction of the confidence sets. Anthropic Claude Opus 5.6 provided AI review of successive drafts and proposed the local identification argument, global identification under surjectivity and its proof, the bounded-interval recovery example, the reverse-KL-type counterexample, the two-sided tent bound, relative-error sampling bounds and the use of simultaneous Clopper--Pearson intervals. Google Gemini~3.1~Pro provided AI review of successive drafts, checked the identification and consistency arguments, and suggested clarifications concerning ties, approximation tolerance, notation and related work.

\clearpage
\begingroup
\small
\begin{thebibliography}{BGP}\raggedright
\bibitem[ASS]{ASS} A. Aswani, Z.-J. M. Shen and A. Siddiq. \href{https://doi.org/10.1287/opre.2017.1705}{Inverse optimization with noisy data}. \emph{Operations Research} 66(3) (2018), 870--892. \href{https://arxiv.org/abs/1507.03266v4}{arXiv:1507.03266v4}.

\bibitem[BDP]{BDP} A. Bloedel, T. Denti and L. Pomatto. \href{https://arxiv.org/abs/2510.03482v2}{Modeling information acquisition: divergences, duality, and discrete choice}. arXiv:2510.03482v2 (2026).

\bibitem[BGP]{BGP} D. Bertsimas, V. Gupta and I. Ch. Paschalidis. \href{https://doi.org/10.1007/s10107-014-0819-4}{Data-driven estimation in equilibrium using inverse optimization}. \emph{Mathematical Programming} 153(2) (2015), 595--633. \href{https://arxiv.org/abs/1308.3397v2}{arXiv:1308.3397v2}.

\bibitem[CP]{CP} C. J. Clopper and E. S. Pearson. \href{https://doi.org/10.1093/biomet/26.4.404}{The use of confidence or fiducial limits illustrated in the case of the binomial}. \emph{Biometrika} 26(4) (1934), 404--413.

\bibitem[D]{D} T. Denti. \href{https://doi.org/10.1257/aer.20211252}{Posterior separable cost of information}. \emph{American Economic Review} 112(10) (2022), 3215--3259.

\bibitem[Hoe]{Hoe} W. Hoeffding. \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}. \emph{Journal of the American Statistical Association} 58(301) (1963), 13--30.

\bibitem[I1]{I1} E. Kato. \href{https://hexagonmath.org/2612.10978}{Identifying rewards and information costs from constrained choice}. Hexagon 2612.10978 (2026).

\bibitem[I2]{I2} E. Kato. \href{https://hexagonmath.org/2612.11147}{Stability of KL choice and finite-design estimation of information costs under a three-point mean constraint}. Hexagon 2612.11147 (2026).

\bibitem[KS]{KS} M. Kuusela and P. B. Stark. \href{https://doi.org/10.1214/17-AOAS1053}{Shape-constrained uncertainty quantification in unfolding steeply falling elementary particle spectra}. \emph{The Annals of Applied Statistics} 11(3) (2017), 1671--1710. \href{https://arxiv.org/abs/1512.00905v4}{arXiv:1512.00905v4}.

\bibitem[LYL]{LYL} X. Lin, Y. Yin and T. Liu. \href{https://arxiv.org/abs/2602.21376v3}{Fenchel-Young estimators of perturbed utility models}. arXiv:2602.21376v3 (2026).

\end{thebibliography}
\endgroup
\end{document}